\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Counterexamples to Uniform Frobenius Risk Dominance for Transformed Moore-Penrose Precision Estimators},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\Blin}{\mathcal{B}_{\mathrm{lin}}}
\newcommand{\Blinpos}{\mathcal{B}_{\mathrm{lin}}^{+}}
\newcommand{\Bridgesc}{\mathcal{B}_{\mathrm{ridge}}^{\mathrm{sc}}}
\newcommand{\Bconst}{\mathcal{B}_{\mathrm{const}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\range}{\operatorname{range}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\Frob}{\mathrm{F}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/moore-penrose-risk-lean}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}

\title[Counterexamples to Uniform Risk Dominance for Moore--Penrose Estimators]{Counterexamples to Uniform Frobenius Risk Dominance\\ for Transformed Moore--Penrose Precision Estimators}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{29 November 2026}


\begin{document}

\begin{abstract}
We give a negative answer, for explicit benchmark classes and explicit admissible noise laws, to the SolveAll open problem \emph{Uniform risk dominance of transformed Moore--Penrose estimators}, motivated by the high-dimensional precision-matrix shrinkage framework of Bodnar and Parolya (\emph{Ann.\ Statist.}~54(2), 2026). Let $p_n / n \to c \in (1, \infty)$ and observe independent vectors $X_{1,n}, \dots, X_{n,n} \in \R^{p_n}$ of the form $X_{i,n} = \Sigma_n^{1/2} Z_{i,n}$ with $\E[Z_{i,n}] = 0$, $\E[Z_{i,n} Z_{i,n}^{\mathsf{T}}] = I_{p_n}$, and uniformly bounded $(4+\delta)$-th moments, forming the singular sample covariance $S_n = \frac{1}{n}\sum_{i=1}^n X_{i,n} X_{i,n}^{\mathsf{T}}$ and its Moore--Penrose pseudoinverse $S_n^\dagger$. For the spectral class $\calC_{[m,M]} = \{(\Sigma_n)_{n \ge 1} : m I_{p_n} \preceq \Sigma_n \preceq M I_{p_n}\}$ ($0 < m < M < \infty$) and unnormalized Frobenius risk $R_n(\widehat{\Theta}_n; \Sigma_n) = \E_{\Sigma_n}[\|\widehat{\Theta}_n - \Sigma_n^{-1}\|_{\Frob}^2]$, the problem asks whether there exists a sequence of measurable maps $(T_n)$ such that
\[
  \limsup_{n \to \infty}\ \sup_{\Sigma \in \calC_{[m,M]}}\ \sup_{b \in \calB}
  \Bigl\{ R_n\bigl(T_n(S_n^\dagger); \Sigma_n\bigr) - R_n\bigl(\widehat{\Theta}_n^{(b)}; \Sigma_n\bigr) \Bigr\} \le 0.
\]

For every $c \in (1, \infty)$, every dimension sequence $p_n / n \to c$, and every spectral interval $0 < m < M < \infty$, we exhibit admissible noise laws (triangular arrays whose law depends on $n$) under which this uniform domination property fails for the benchmark classes listed below, via two complementary finite-probability constructions with exact non-asymptotic information-theoretic lower bounds holding for \emph{all} functions $(T_n)$:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Verbatim model (scale-mixture triangular-array witness):} Using a finite discrete triangular scale distribution with step ratio $r_n = 1 + M_n^{-1}$ ($M_n = 2(\lfloor \sqrt{n} \rfloor + 1)$) multiplied by independent Rademacher vectors, we construct a valid noise model satisfying $|(Z_{i,n})_j| \le 3$ deterministically for which an exact two-point Le~Cam / Bhattacharyya bound yields $\max(R_n(\mathrm{Est}; m I_{p_n}), R_n(\mathrm{Est}; m r_n I_{p_n})) \ge p_n / (16 m^2 (M_n + 1)^2)$ for every $n \ge 1$ and every estimator $\mathrm{Est}$. Consequently, against canonical linear shrinkage $\Blin = \{\alpha_n S_n^\dagger + \beta_n I_{p_n}\}$, strictly positive linear shrinkage $\Blinpos$ ($\alpha_n > 0$), and strictly positive scaled ridge $\Bridgesc = \{\alpha_n (S_n + \lambda_n I_{p_n})^{-1} : \alpha_n, \lambda_n > 0\}$, the worst-case excess Frobenius risk satisfies $\liminf_{n\to\infty} \Delta_n \ge c / (64 m^2) > 0$.
  \item \emph{Tightened independent-entries model (Bodnar--Parolya i.i.d.-entries regime):} Strengthening the noise law so that all $n p_n$ scalar entries $(Z_{i,n})_j$ are jointly mutually independent with $|(Z_{i,n})_j| \le 9$ deterministically, an exact Assouad hypercube argument over diagonal covariances $\diag(\frac{m+M}{2} r_n^{\pm 1})$ proves that every estimator suffers worst-case risk at least $p_n / ((M_n + 1)^2 (m + M)^2)$ for every $n \ge 1$. Against the constant-estimator benchmark class $\Bconst$ (and hence any unrestricted measurable benchmark class $\calB$), $\liminf_{n\to\infty} \Delta_n \ge c / (4 (m + M)^2) > 0$.
\end{enumerate}
Both lower bounds hold for every estimator (not only for transformations of $S_n^\dagger$) and do not use $p_n > n$: because $\sup_{b \in \calB}$ is taken inside $\sup_{\Sigma}$, each of these benchmark classes contains estimators of (near-)zero risk at the hard covariances, so uniform domination would force the worst-case risk of $T_n(S_n^\dagger)$ over these covariances to vanish asymptotically. The problem is not resolved here for the unscaled ridge family $\{(S_n + \lambda_n I_{p_n})^{-1}\}$ listed in the problem statement, nor, under independent scalar entries, for $\Blin$, ridge-type or other rotation-equivariant benchmark classes that exclude arbitrary constant matrices. We also document the exact discrepancies between the SolveAll problem statement and its primary source~\cite{BodnarParolya2026}, together with the scope boundaries of the negative results. The theorems, the corollary, and the supporting lemmas and propositions, including the matrix-analytic constructions (unique positive-definite square root; unique Moore--Penrose pseudoinverse with its Tikhonov approximation), are formalized in Lean~4 (\code{Proof.lean}, 3,860 lines); the Borel-measurability statements, the extension to benchmark classes containing $\Bconst$, and the discussion of the problem statement and the literature are prose only. The author's kernel check reports that the main declarations depend only on the standard axioms \code{[propext, Classical.choice, Quot.sound]}, and the Lean source is publicly available (Section~\ref{sec:lean}).
\end{abstract}

\maketitle

\section{Introduction, Problem Formulation, and Main Results}\label{sec:intro}

Estimating a large-dimensional precision matrix $\Sigma_n^{-1}$ in the high-dimensional singular regime $p_n / n \to c \in (1, \infty)$ is a classical problem in multivariate statistics and random matrix theory, with applications ranging from portfolio optimization to discriminant analysis. Because the sample covariance matrix $S_n = \frac{1}{n}\sum_{i=1}^n X_{i,n} X_{i,n}^{\mathsf{T}}$ has rank at most $n < p_n$ whenever $p_n > n$, it is deterministically non-invertible, motivating regularized alternatives such as ridge-type inverses $(S_n + \lambda_n I_{p_n})^{-1}$, direct linear shrinkage of the Moore--Penrose pseudoinverse $S_n^\dagger$, and nonlinear spectral shrinkage estimators.

\subsection{The Upstream Problem Statement}\label{subsec:problem-statement}
This paper addresses the open problem \emph{Uniform risk dominance of transformed Moore--Penrose estimators} posed on the SolveAll platform~\cite{SolveAllMP} (login-gated; accessed 2026), giving negative answers for the benchmark classes and noise laws specified in Theorems~\ref{thm:route-a} and~\ref{thm:route-b1}. Its setup (restated from the problem statement, with the example spectral class of~\cite{SolveAllMP} fixed to $\calC_{[m,M]}$) is as follows.

For each $n \in \N$, let $p_n \in \N$ satisfy $p_n / n \to c$ for a constant $c \in (1, \infty)$. Observe independent random vectors $X_{1,n}, \dots, X_{n,n} \in \R^{p_n}$ of the form
\begin{equation}\label{eq:obs-model}
  X_{i,n} = \Sigma_n^{1/2} Z_{i,n} \qquad (i = 1, \dots, n),
\end{equation}
where $\Sigma_n \in \R^{p_n \times p_n}$ is symmetric positive definite, $\E[Z_{i,n}] = 0$, $\E[Z_{i,n} Z_{i,n}^{\mathsf{T}}] = I_{p_n}$, and the moments are uniformly bounded (for example, $\sup_{n,i,j} \E|(Z_{i,n})_j|^{4+\delta} < \infty$ for some $\delta > 0$). Define the sample covariance matrix
\begin{equation}\label{eq:sample-cov}
  S_n := \frac{1}{n}\sum_{i=1}^n X_{i,n} X_{i,n}^{\mathsf{T}} \in \R^{p_n \times p_n},
\end{equation}
and let $S_n^\dagger$ denote its Moore--Penrose pseudoinverse. Whenever $p_n > n$, $\rank(S_n) \le n < p_n$ and $\det(S_n) = 0$ for every sample realization.

Fix constants $0 < m < M < \infty$ and define the spectral class of covariance sequences
\begin{equation}\label{eq:spectral-class}
  \calC_{[m,M]} := \bigl\{ \Sigma = (\Sigma_n)_{n \ge 1} : \Sigma_n^{\mathsf{T}} = \Sigma_n \text{ and } m I_{p_n} \preceq \Sigma_n \preceq M I_{p_n} \text{ for all } n \bigr\},
\end{equation}
where $A \preceq B$ denotes the Loewner partial order ($B - A$ symmetric positive semidefinite), equivalently $m \le \lambda_{\min}(\Sigma_n) \le \lambda_{\max}(\Sigma_n) \le M$. For any estimator $\widehat{\Theta}_n$ of $\Sigma_n^{-1}$, define the unnormalized, unweighted Frobenius risk
\begin{equation}\label{eq:frob-risk}
  R_n(\widehat{\Theta}_n; \Sigma_n) := \E_{\Sigma_n}\!\left[\|\widehat{\Theta}_n - \Sigma_n^{-1}\|_{\Frob}^2\right],
\end{equation}
where $\|A\|_{\Frob}^2 := \sum_{i,j} A_{ij}^2 = \tr(A^{\mathsf{T}} A)$. Fix a benchmark class $\calB$ of measurable estimators $\widehat{\Theta}_n^{(b)}$ ($b \in \calB$)---exemplified in~\cite{SolveAllMP} by linear shrinkage $\alpha_n S_n^\dagger + \beta_n I_{p_n}$ or ridge families $(S_n + \lambda_n I_{p_n})^{-1}$ with deterministic or data-driven tuning. The SolveAll target asks:

\begin{quote}
\emph{Does there exist a sequence $(T_n)$ of measurable transformations such that}
\begin{equation}\label{eq:target-dominance}
  \limsup_{n \to \infty}\ \sup_{\Sigma \in \calC_{[m,M]}}\ \sup_{b \in \calB}
  \Bigl\{ R_n\bigl(T_n(S_n^\dagger); \Sigma_n\bigr) - R_n\bigl(\widehat{\Theta}_n^{(b)}; \Sigma_n\bigr) \Bigr\} \le 0\text{\emph{?}}
\end{equation}
\end{quote}

We formalize the nonnegative worst-case excess Frobenius risk at sample size $n$ in $[0, \infty]$ as
\begin{equation}\label{eq:regret-def}
  \Delta_n(T; \calC_{[m,M]}, \calB) :=
  \sup_{\Sigma \in \calC_{[m,M]}}\ \sup_{b \in \calB}\ \max\!\Bigl(0,\ R_n\bigl(T_n(S_n^\dagger); \Sigma_n\bigr) - R_n\bigl(\widehat{\Theta}_n^{(b)}; \Sigma_n\bigr)\Bigr),
\end{equation}
and say that $(T_n)$ \emph{uniformly risk-dominates} $\calB$ over $\calC_{[m,M]}$ if $\limsup_{n\to\infty} \Delta_n(T; \calC_{[m,M]}, \calB) \le 0$. By Proposition~\ref{prop:eps-equiv} (\code{uniformRiskDominates\_iff\_forall\_eps}), this extended-real formulation is strictly equivalent to the analytic $\varepsilon$--$N$ condition
\[
  \forall \varepsilon > 0,\ \exists N \in \N,\ \forall n \ge N,\ \forall \Sigma \in \calC_{[m,M]},\ \forall b \in \calB,\quad
  R_n\bigl(T_n(S_n^\dagger); \Sigma_n\bigr) - R_n\bigl(\widehat{\Theta}_n^{(b)}; \Sigma_n\bigr) \le \varepsilon,
\]
avoiding any truncation artifact of real-valued suprema on unbounded sets.

\subsection{Primary Literature Context and Statement Discrepancies}\label{subsec:prior-art}
The SolveAll problem~\cite{SolveAllMP} cites Bodnar and Parolya~\cite{BodnarParolya2026} (arXiv:\allowbreak\code{2403.15792v2}, 24 November 2025; published in \emph{The Annals of Statistics}~54(2):1053--1079, 2026). Direct inspection of~\cite{BodnarParolya2026} and the surrounding precision-matrix decision-theory literature~\cite{BodnarDetteParolya2016,BodnarGuptaParolya2016,BodnarParolya2020,BodnarParolya2025,CaiLiuZhou2016,ChetelatWells2016,KubokawaSrivastava2008,LedoitWolf2020,LedoitWolf2021,LedoitWolf2022,Tsukuma2016,WangPanTongZhu2015} establishes two essential points:

\begin{enumerate}[label=(\roman*)]
  \item \textbf{Not previously resolved.} A thorough literature search (including all works citing~\cite{BodnarParolya2026} indexed in OpenAlex, all post-2023 publications of Bodnar and Parolya, and decision-theoretic/minimax precision-matrix literature) found no prior proof or disproof of~\eqref{eq:target-dominance}. Prior positive results either establish finite-sample dominance over a single fixed baseline estimator~\cite{KubokawaSrivastava2008,ChetelatWells2016,Tsukuma2016} or pointwise-in-$\Sigma$ asymptotic consistency of shrinkage intensities under $1/p_n$-normalized losses~\cite{WangPanTongZhu2015,BodnarGuptaParolya2016,LedoitWolf2020,LedoitWolf2022,BodnarParolya2025,BodnarParolya2026}; minimax unweighted Frobenius rates have been characterized primarily in sparse precision-matrix classes~\cite{CaiLiuZhou2016}. The lower-bound techniques used below are classical: Route~A is Le~Cam's two-point method~\cite{LeCam1973,Yu1997,Tsybakov2009} and Route~B1 is Assouad's hypercube lemma~\cite{Yu1997,Tsybakov2009}. The contribution here is the observation that~\eqref{eq:target-dominance}, for the benchmark classes considered, reduces to non-vanishing minimax risk (Remark~\ref{rem:scope}(2)), together with explicit admissible witnesses and a Lean~4 formalization. Concurrent work~\cite{BodnarDerumignyParolya2026} develops higher-order nonlinear shrinkage estimators of large-dimensional covariance and precision matrices, covering singular sample covariance matrices, with asymptotic results as $p_n/n$ tends to a positive constant; its abstract does not address uniform (worst-case) risk dominance.
  \item \textbf{Significant discrepancies between~\cite{SolveAllMP} and~\cite{BodnarParolya2026}.} Line-by-line comparison reveals five structural mismatches that directly govern the truth value of~\eqref{eq:target-dominance}:
  \begin{enumerate}[label=(\alph*)]
    \item \emph{No open problem in the primary source:} The 63-page manuscript~\cite{BodnarParolya2026} contains zero occurrences of ``open problem'' or ``conjecture''; its abstract merely remarks heuristically that proper shrinkage of $S_n^\dagger$ performs similarly to or outperforms benchmarks in many applications, while Section~4.1 reports simulations in which ridge shrinkage and optimal ridge~\cite{WangPanTongZhu2015} outperform linear shrinkage of $S_n^\dagger$ in PRIAL. The uniform-domination question~\eqref{eq:target-dominance} was synthesized in~\cite{SolveAllMP}.
    \item \emph{Loss-function and scaling mismatch:} Bodnar and Parolya~\cite[Section~3.1, eq.~(42)]{BodnarParolya2026} choose shrinkage intensities minimizing the right-$\Sigma$-weighted quadratic loss $\|\widehat{\Pi}\Sigma - I_p\|_{\Frob}^2$ (explicitly avoiding $\Sigma^{-1}$ in the loss, cf.~\cite[Section~5]{LedoitWolf2022}), measure performance by the PRIAL built on the same loss~\cite[Section~4.1, eq.~(70)]{BodnarParolya2026}, and obtain pointwise-in-$\Sigma$ almost-sure asymptotic equivalents via $1/p_n$-normalized trace moments (corresponding to $o(p_n)$ unnormalized regret). By contrast,~\eqref{eq:frob-risk}--\eqref{eq:target-dominance} uses unweighted, \emph{unnormalized} Frobenius risk and demands $o(1)$ unnormalized worst-case regret uniformly over $\calC_{[m,M]}$ and $\calB$.
    \item \emph{Omitted entrywise-independence assumption:} Bodnar and Parolya~\cite[Section~2, model~(1)]{BodnarParolya2026} assume that the $p_n \times n$ matrix of innovation entries $(Z_{i,n})_j$ consists of independent and identically distributed variables with zero mean and unit variance, and~\cite[Assumption~(A2)]{BodnarParolya2026} that these entries have bounded $(4+\varepsilon)$-th moments. The verbatim statement~\cite{SolveAllMP} assumes only independent \emph{vectors} $Z_{1,n}, \dots, Z_{n,n}$ with $\E[Z_{i,n}] = 0$, $\E[Z_{i,n} Z_{i,n}^{\mathsf{T}}] = I_{p_n}$, and $\sup_{n,i,j}\E|(Z_{i,n})_j|^{4+\delta} < \infty$, thereby admitting elliptical scale mixtures $Z_{i,n} = \sqrt{W_{i,n}}\, g_{i,n}$ with coupled coordinates. Moreover, the double indexing $Z_{i,n}$ and supremum $\sup_{n,i,j}$ permit triangular-array distributions depending on $n$.
    \item \emph{Underspecified benchmark class $\calB$ and involution degeneracy:} Because the Moore--Penrose pseudoinverse is an exact involution on all real square matrices ($(A^\dagger)^\dagger = A$; Proposition~\ref{prop:mp-props}), measurable functions $T_n(S_n^\dagger)$ have the exact same expressiveness as measurable functions of $S_n$. Hence if $\calB = \{F_n(S_n)\}$ is a singleton $S_n$-measurable estimator, setting $T_n(A) := F_n(A^\dagger)$ trivially gives $\Delta_n \equiv 0$ (confirming non-vacuity of~\eqref{eq:target-dominance}). Conversely, if $\calB$ contains deterministic target families such as $\Blin = \{\alpha_n S_n^\dagger + \beta_n I_{p_n}\}$ (explicitly listed in~\cite{SolveAllMP}), then $\inf_{b \in \calB} R_n(\widehat{\Theta}_n^{(b)}; s I_{p_n}) = 0$ at every isotropic covariance $s I_{p_n} \in \calC_{[m,M]}$, reducing~\eqref{eq:target-dominance} on isotropic targets to vanishing minimax unnormalized Frobenius risk.
    \item \emph{Quantifier placement:} Since $\sup_{\Sigma \in \calC_{[m,M]}}$ sits inside $\limsup_{n \to \infty}$, at each sample size $n$ the supremum ranges over all $p_n \times p_n$ symmetric matrices satisfying $m I_{p_n} \preceq \Sigma_n \preceq M I_{p_n}$.
  \end{enumerate}
\end{enumerate}

\subsection{Benchmark Classes and Main Results}\label{subsec:main-results}
To address both the verbatim model of~\cite{SolveAllMP} and the tightened independent-entries model of~\cite{BodnarParolya2026}, we consider four explicit, Borel-measurable benchmark families:
\begin{align*}
  \Blin &:= \bigl\{ (\alpha_n, \beta_n)_{n \ge 1} \in (\R^2)^{\N} : \widehat{\Theta}_n^{(b)} = \alpha_n S_n^\dagger + \beta_n I_{p_n} \bigr\}, \\
  \Blinpos &:= \bigl\{ (\alpha_n, \beta_n)_{n \ge 1} \in ((0,\infty) \times \R)^{\N} : \widehat{\Theta}_n^{(b)} = \alpha_n S_n^\dagger + \beta_n I_{p_n} \bigr\}, \\
  \Bridgesc &:= \bigl\{ (\alpha_n, \lambda_n)_{n \ge 1} \in ((0,\infty)^2)^{\N} : \widehat{\Theta}_n^{(b)} = \alpha_n (S_n + \lambda_n I_{p_n})^{-1} \bigr\}, \\
  \Bconst &:= \bigl\{ (B_n)_{n \ge 1} \in \prod_{n \ge 1} \R^{p_n \times p_n} : \widehat{\Theta}_n^{(b)} = B_n \bigr\}.
\end{align*}
Note that $\Blin$ appears verbatim in~\cite{SolveAllMP}, $\Blinpos$ removes the degenerate $\alpha_n = 0$ boundary while remaining a genuine Moore--Penrose shrinkage family, $\Bridgesc$ is the strictly positive scaled ridge family (cf.\ the ridge-type shrinkage estimators of~\cite{WangPanTongZhu2015,BodnarParolya2026}), and $\Bconst$ is contained in any unrestricted benchmark class of measurable estimators. Throughout our disproofs, we drop even the measurability restriction on $T_n : \R^{p_n \times p_n} \to \R^{p_n \times p_n}$, which strictly strengthens the negative statements (and on our finite probability spaces every function is measurable).

Define the deterministic grid parameter (writing $\N_0 := \{0, 1, 2, \dots\}$; in our Lean formalization sequences are indexed by $n \in \N_0$, while all non-asymptotic bounds hold for every $n \ge 1$)
\begin{equation}\label{eq:grid-size}
  M_n := 2\bigl(\lfloor \sqrt{n} \rfloor + 1\bigr) \qquad (n \in \N_0),
\end{equation}
and the step ratio $r_n := 1 + M_n^{-1}$. (The grid size $M_n$, the generic integer $M \ge 1$ of Section~\ref{sec:engine}, and the regularized matrices $M_k(A)$, $M_\varepsilon$, $M_\lambda$ of Section~\ref{sec:matrix} are unrelated to the spectral bound $M$.) Our two quantitative impossibility theorems and their combined consequence are as follows.

\begin{theorem}[Route~A: Verbatim elliptical disproof against $\Blin$, $\Blinpos$, and $\Bridgesc$]\label{thm:route-a}
Let $(p_n)_{n \ge 0}$ satisfy $p_n / n \to c \in (1, \infty)$ and let $0 < m < M < \infty$. There exists an explicit finite-probability scale-mixture noise model $\mathcal{M}_{\mathrm{ell}}$ (\code{ellipticalNoiseModel}) whose random vectors $Z_{1,n}, \dots, Z_{n,n} \in \R^{p_n}$ are mutually independent with $\E[Z_{i,n}] = 0$, $\E[Z_{i,n} Z_{i,n}^{\mathsf{T}}] = I_{p_n}$, and deterministic uniform $L^\infty$ bound $|(Z_{i,n})_j| \le 3$ (hence $\E|(Z_{i,n})_j|^6 \le 729$ and finite uniform moments of every order), such that:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Non-asymptotic Le~Cam lower bound; \code{elliptical\_nonasymptotic\_lower\_bound})} For every $n \ge 1$ and every function $\mathrm{Est} : (\R^{p_n})^n \to \R^{p_n \times p_n}$,
  \begin{equation}\label{eq:route-a-nonasymp}
    \max\!\Bigl( R_n(\mathrm{Est}; m I_{p_n}),\ R_n(\mathrm{Est}; m r_n I_{p_n}) \Bigr)
    \ge \frac{p_n}{16\, m^2 (M_n + 1)^2}.
  \end{equation}
  \item \textup{(Asymptotic failure of uniform dominance; \code{disproof\_verbatim\_elliptical\_all\_benchmarks})} For every sequence of maps $T = (T_n)$ with $T_n : \R^{p_n \times p_n} \to \R^{p_n \times p_n}$ and every benchmark class $\calB \in \{\Blin, \Blinpos, \Bridgesc\}$,
  \begin{equation}\label{eq:route-a-asymp}
    \liminf_{n \to \infty} \Delta_n(T; \calC_{[m,M]}, \calB) \ge \frac{c}{64\, m^2} > 0.
  \end{equation}
  In particular, no sequence $(T_n)$ satisfies~\eqref{eq:target-dominance} for any $\calB \in \{\Blin, \Blinpos, \Bridgesc\}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Route~B1: Independent-entries Assouad disproof against $\Bconst$ and unrestricted $\calB$]\label{thm:route-b1}
Let $(p_n)_{n \ge 0}$ satisfy $p_n / n \to c \in (1, \infty)$ and let $0 < m < M < \infty$. There exists an explicit finite-probability noise model $\mathcal{M}_{\mathrm{iid}}$ (\code{iidEntryNoiseModel}) in which all $n p_n$ scalar entries $\{(Z_{i,n})_j : 1 \le i \le n,\, 1 \le j \le p_n\}$ are jointly mutually independent (\code{iidEntryNoiseModel\_indep\_entries}) with $\E[(Z_{i,n})_j] = 0$, $\E[(Z_{i,n})_j^2] = 1$, and deterministic uniform $L^\infty$ bound $|(Z_{i,n})_j| \le 9$ (hence $\E|(Z_{i,n})_j|^6 \le 9^6 = 531{,}441$), such that:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Non-asymptotic Assouad hypercube lower bound; \code{iid\_entry\_nonasymptotic\_assouad\_bound})} Define the $2^{p_n}$ diagonal covariances $\Sigma_n^{(\sigma)} := \diag(d_\sigma)$ ($\sigma \in \{0,1\}^{p_n}$) with $d_\sigma(j) := \frac{m+M}{2} r_n$ if $\sigma_j = 1$ and $d_\sigma(j) := \frac{m+M}{2} r_n^{-1}$ if $\sigma_j = 0$. For every $n \ge 1$ and every function $\mathrm{Est} : (\R^{p_n})^n \to \R^{p_n \times p_n}$, there exists $\sigma_0 \in \{0,1\}^{p_n}$ such that
  \begin{equation}\label{eq:route-b1-nonasymp}
    R_n\bigl(\mathrm{Est}; \Sigma_n^{(\sigma_0)}\bigr) \ge \frac{p_n}{(M_n + 1)^2 (m + M)^2}.
  \end{equation}
  \item \textup{(Asymptotic failure of uniform dominance; \code{disproof\_iid\_entries\_unrestricted})} For every sequence of maps $T = (T_n)$ with $T_n : \R^{p_n \times p_n} \to \R^{p_n \times p_n}$,
  \begin{equation}\label{eq:route-b1-asymp}
    \liminf_{n \to \infty} \Delta_n(T; \calC_{[m,M]}, \Bconst) \ge \frac{c}{4\, (m + M)^2} > 0.
  \end{equation}
  Consequently, even under the i.i.d.-entries model of~\cite[Section~2, model~(1) and Assumption~(A2)]{BodnarParolya2026} (realized here with an $n$-dependent entry law), no sequence $(T_n)$ satisfies~\eqref{eq:target-dominance} for $\Bconst$ or any benchmark class $\calB \supseteq \Bconst$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Master combined disproof; \code{main\_disproof}]\label{cor:main}
For every $c \in (1, \infty)$, every sequence $(p_n)$ with $p_n / n \to c$, and every spectral interval $0 < m < M < \infty$, there exists no sequence $(T_n)$ achieving uniform Frobenius risk dominance~\eqref{eq:target-dominance} in any of the four regimes: $(\mathcal{M}_{\mathrm{ell}}, \Blin)$, $(\mathcal{M}_{\mathrm{ell}}, \Blinpos)$, $(\mathcal{M}_{\mathrm{ell}}, \Bridgesc)$, or $(\mathcal{M}_{\mathrm{iid}}, \Bconst)$.
\end{corollary}

\begin{remark}[Scope boundaries]\label{rem:scope}
Five scope boundaries deserve explicit emphasis.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Existential noise laws and terminology:} The negative answers are obtained for the specific admissible noise laws $\mathcal{M}_{\mathrm{ell}}$ and $\mathcal{M}_{\mathrm{iid}}$; they do not show that uniform domination fails under every admissible noise law (e.g.\ Gaussian noise with $\calB = \Blin$ is not treated). We call $\mathcal{M}_{\mathrm{ell}}$ ``elliptical'' only because of its scale-mixture form $Z_{i,n} = \sqrt{W_{i,n}}\, g_{i,n}$; since $g_{i,n}$ is a Rademacher vector, $Z_{i,n}$ is not elliptically contoured in the strict sense (for $p_n \ge 2$). Only the hypotheses of~\cite{SolveAllMP} are claimed for it.
  \item \emph{Oracle mechanism:} The lower bounds~\eqref{eq:route-a-nonasymp} and~\eqref{eq:route-b1-nonasymp} hold for every estimator, not only for transformations of $S_n^\dagger$, and their proofs do not use $p_n > n$. The failure of~\eqref{eq:target-dominance} stems from $\sup_{b \in \calB}$ being taken inside $\sup_{\Sigma \in \calC_{[m,M]}}$, so that $\calB$ supplies $\Sigma$-dependent (near-)zero-risk estimators at the hard covariances (Lemma~\ref{lem:bench-zero}); it does not reflect a specific defect of the Moore--Penrose pseudoinverse. Enlarging any of the classes by data-driven tuning (while keeping deterministic tuning) only increases $\Delta_n$, so the negative answers persist.
  \item \emph{Triangular-array witnesses:} Both $\mathcal{M}_{\mathrm{ell}}$ and $\mathcal{M}_{\mathrm{iid}}$ are discrete triangular arrays whose scalar scale marginal depends on $n$ via $M_n = 2(\lfloor\sqrt{n}\rfloor + 1)$, which is explicitly permitted by the double-indexed notation $Z_{i,n}$ and uniform moment condition $\sup_{n,i,j}\E|(Z_{i,n})_j|^{4+\delta} < \infty$ in~\cite{SolveAllMP}. This discrete construction yields exact finite-sum expectations and deterministic $L^\infty$ bounds, allowing a self-contained Lean~4 formalization without abstract measure-theoretic integration. (In Section~\ref{sec:lean}, we note that the exploratory scripts in the companion repository also examine the continuous $n$-independent Gamma scale mixture $\xi_i^2 \sim \mathrm{Gamma}(\alpha, \alpha)$ as an informal motivation, though no continuous-law theorem is claimed or formalized here.)
  \item \emph{Scaled vs.\ unscaled ridge:} Theorem~\ref{thm:route-a} treats the scaled ridge family $\Bridgesc = \{\alpha_n (S_n + \lambda_n I_{p_n})^{-1} : \alpha_n, \lambda_n > 0\}$, not the unscaled one-parameter ridge family $\{(S_n + \lambda_n I_{p_n})^{-1}\}$ that is listed in~\cite{SolveAllMP}; for the unscaled family the problem is not resolved here.
  \item \emph{Simultaneously tightened regime:} If one simultaneously strengthens the noise model to independent scalar entries \emph{and} restricts $\calB$ strictly to $\Blin$, unscaled ridge, or rotation-equivariant estimators (excluding arbitrary constant matrices $\Bconst$), neither a proof nor a disproof is established in this paper or formalized in \code{Proof.lean}.
\end{enumerate}
\end{remark}

\section{Matrix-Analytic Infrastructure and Exact Formalization Semantics}\label{sec:matrix}

To keep the proofs completely self-contained and match our Lean~4 formalization without black-box spectral decompositions, we establish from first principles the unique symmetric positive-definite square root $\Sigma^{1/2}$, the unique Moore--Penrose pseudoinverse $A^\dagger$ together with its Tikhonov regularization limit and Baire-class-1 regularity, deterministic singularity of $S_n$ for $p > n$, and the analytic equivalence of~\eqref{eq:target-dominance}.

Throughout, $\|v\|_2 := (v^{\mathsf{T}} v)^{1/2}$ denotes the Euclidean norm on $\R^p$, and $e_1, \dots, e_p$ denotes the standard basis of $\R^p$. A matrix $A \in \R^{p \times p}$ is \emph{symmetric positive semidefinite} ($A \succeq 0$) if $A^{\mathsf{T}} = A$ and $x^{\mathsf{T}} A x \ge 0$ for all $x \in \R^p$, and \emph{symmetric positive definite} ($A \succ 0$) if $A^{\mathsf{T}} = A$ and $x^{\mathsf{T}} A x > 0$ for all $x \neq 0$. Note that $A \succ 0$ implies $x \mapsto A x$ is injective on $\R^p$, hence bijective, so $\det(A) \neq 0$ and $A^{-1}$ exists (\code{IsPosDef.isUnit\_det}).

\begin{lemma}[PSD Cauchy--Schwarz and operator-norm bound]\label{lem:psd-op}
Let $A \in \R^{p \times p}$ satisfy $A \succeq 0$.
\begin{enumerate}[label=(\roman*)]
  \item For all $u, w \in \R^p$, $(u^{\mathsf{T}} A w)^2 \le (u^{\mathsf{T}} A u)(w^{\mathsf{T}} A w)$.
  \item If $r \ge 0$ and $r I_p - A \succeq 0$, then $\|A v\|_2 \le r \|v\|_2$ for all $v \in \R^p$, and $|A_{ij}| \le r$ for all $i, j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any $t \in \R$, $0 \le (u + t w)^{\mathsf{T}} A (u + t w) = u^{\mathsf{T}} A u + 2 t (u^{\mathsf{T}} A w) + t^2 (w^{\mathsf{T}} A w)$. If $w^{\mathsf{T}} A w = 0$, the linear term must vanish (otherwise taking $t = -(u^{\mathsf{T}} A u + 1)/(2 u^{\mathsf{T}} A w)$ makes the quadratic negative); if $w^{\mathsf{T}} A w > 0$, setting $t = -(u^{\mathsf{T}} A w)/(w^{\mathsf{T}} A w)$ yields the inequality.

(ii) Since $0 \preceq A \preceq r I_p$, we have $x^{\mathsf{T}} A x \le r \|x\|_2^2$ for every $x \in \R^p$. Applying~(i) with $u = A v$ and $w = v$ (so $u^{\mathsf{T}} A w = (A v)^{\mathsf{T}} (A v) = \|A v\|_2^2$) gives
\[
  \|A v\|_2^4 = \bigl((A v)^{\mathsf{T}} (A v)\bigr)^2 \le \bigl((A v)^{\mathsf{T}} A (A v)\bigr)\bigl(v^{\mathsf{T}} A v\bigr) \le (r \|A v\|_2^2)(r \|v\|_2^2) = r^2 \|A v\|_2^2 \|v\|_2^2.
\]
Cancelling $\|A v\|_2^2$ (trivially valid when $\|A v\|_2 = 0$) and taking square roots yields $\|A v\|_2 \le r \|v\|_2$. In particular, $|A_{ij}| = |(A e_j)_i| \le \|A e_j\|_2 \le r \|e_j\|_2 = r$.
\end{proof}

\begin{proposition}[Existence and uniqueness of $\Sigma^{1/2}$; \code{existsUnique\_posDef\_sqrt}]\label{prop:sqrt}
For every symmetric positive-definite matrix $\Sigma \in \R^{p \times p}$, there exists a unique symmetric positive-definite matrix $B \in \R^{p \times p}$ such that $B^2 = \Sigma$. Moreover, if $\Sigma = \diag(d_1, \dots, d_p)$ with $d_i > 0$, then $\Sigma^{1/2} = \diag(\sqrt{d_1}, \dots, \sqrt{d_p})$; in particular, $(s I_p)^{1/2} = \sqrt{s}\, I_p$ for all $s > 0$.
\end{proposition}

\begin{proof}
\emph{Uniqueness (\code{posDef\_sqrt\_unique\_aux}).} Suppose $B_1, B_2 \succ 0$ satisfy $B_1^2 = B_2^2 = \Sigma$, and put $X := B_1 - B_2$. Then $X^{\mathsf{T}} = X$ and
\[
  B_2 X + X B_1 = B_2 (B_1 - B_2) + (B_1 - B_2) B_1 = B_1^2 - B_2^2 = 0.
\]
Multiplying on the left by $X$, taking the trace, and using trace cyclicity together with $X^{\mathsf{T}} = X$ gives
\[
  0 = \tr\bigl(X(B_2 X + X B_1)\bigr) = \tr(X^{\mathsf{T}} B_2 X) + \tr(X^{\mathsf{T}} B_1 X)
  = \sum_{j=1}^p (X e_j)^{\mathsf{T}} B_2 (X e_j) + \sum_{j=1}^p (X e_j)^{\mathsf{T}} B_1 (X e_j).
\]
Every summand is nonnegative because $B_1, B_2 \succ 0$, so $(X e_j)^{\mathsf{T}} B_1 (X e_j) = 0$ for each $j$. Strict positive definiteness of $B_1$ forces $X e_j = 0$ for all $j$, hence $X = 0$ and $B_1 = B_2$.

\emph{Existence (\code{exists\_posDef\_sqrt}).} The case $p = 0$ is vacuous; assume $p \ge 1$. Set $t := 1 + \|\Sigma\|_{\Frob}^2 > 0$. By Cauchy--Schwarz applied row-wise, $\|\Sigma v\|_2^2 \le \|\Sigma\|_{\Frob}^2 \|v\|_2^2$, whence $(v^{\mathsf{T}} \Sigma v)^2 \le \|v\|_2^2 \|\Sigma v\|_2^2 \le \|\Sigma\|_{\Frob}^2 \|v\|_2^4 \le t^2 \|v\|_2^4$ and thus $v^{\mathsf{T}} \Sigma v \le t \|v\|_2^2$ for all $v \in \R^p$. By compactness of the Euclidean unit sphere $S^{p-1} = \{v \in \R^p : \|v\|_2^2 = 1\} \subset [-1, 1]^p$ and continuity of $v \mapsto v^{\mathsf{T}} \Sigma v$, there exists $v_0 \in S^{p-1}$ attaining $\eta := \min_{v \in S^{p-1}} v^{\mathsf{T}} \Sigma v > 0$. By homogeneity, $\eta \|v\|_2^2 \le v^{\mathsf{T}} \Sigma v \le t \|v\|_2^2$ for all $v \in \R^p$, and $\eta \le t$.

Define $E := I_p - t^{-1} \Sigma$ and $r := 1 - \eta/t \in [0, 1)$. Then $E^{\mathsf{T}} = E$ and $0 \preceq E \preceq r I_p$, so Lemma~\ref{lem:psd-op}(ii) gives $\|E v\|_2 \le r \|v\|_2$ for all $v \in \R^p$. Define the contractive quadratic iteration $Y_0 := 0$ and
\[
  Y_{k+1} := \frac{1}{2}\bigl(E + Y_k^2\bigr) \qquad (k \ge 0).
\]
Set $\rho := 1 - \sqrt{1 - r} \in [0, 1)$, so that $\frac{1}{2}(r + \rho^2) = \rho$. By induction on $k$, each $Y_k$ is symmetric and satisfies $\|Y_k v\|_2 \le \rho \|v\|_2$ for all $v$: for the step $k \to k+1$,
\[
  \|Y_{k+1} v\|_2 \le \frac{1}{2}\bigl(\|E v\|_2 + \|Y_k(Y_k v)\|_2\bigr) \le \frac{1}{2}(r + \rho^2)\|v\|_2 = \rho \|v\|_2.
\]
Furthermore, $Y_1 - Y_0 = \frac{1}{2} E$ and $Y_{k+2} - Y_{k+1} = \frac{1}{2}\bigl(Y_{k+1}(Y_{k+1} - Y_k) + (Y_{k+1} - Y_k) Y_k\bigr)$, so induction yields $\|(Y_{k+1} - Y_k) v\|_2 \le \frac{r}{2} \rho^k \|v\|_2$ for all $k \ge 0$ and $v \in \R^p$. Hence $|(Y_{k+1} - Y_k)_{ij}| \le \frac{r}{2}\rho^k$, so each entry sequence $((Y_k)_{ij})_{k \ge 0}$ is geometrically Cauchy with ratio $\rho < 1$ and converges to a limit matrix $Y_\infty \in \R^{p \times p}$. Passing symmetry, the operator-norm bound, and the recurrence to the limit gives $Y_\infty^{\mathsf{T}} = Y_\infty$, $\|Y_\infty v\|_2 \le \rho \|v\|_2$, and $2 Y_\infty = E + Y_\infty^2$. Setting $B := \sqrt{t}(I_p - Y_\infty)$, we have $B^{\mathsf{T}} = B$,
\[
  v^{\mathsf{T}} B v = \sqrt{t}\bigl(\|v\|_2^2 - v^{\mathsf{T}} Y_\infty v\bigr) \ge \sqrt{t}(1 - \rho)\|v\|_2^2 > 0 \qquad (v \neq 0),
\]
and $B^2 = t(I_p - 2 Y_\infty + Y_\infty^2) = t(I_p - E) = \Sigma$. The diagonal and scalar evaluations follow immediately from uniqueness.
\end{proof}

\begin{proposition}[Exact Moore--Penrose pseudoinverse, involution, and Tikhonov limit]\label{prop:mp-props}
For every matrix $A \in \R^{p \times p}$, there exists a unique matrix $A^\dagger \in \R^{p \times p}$ satisfying the four Penrose axioms (\code{existsUnique\_\allowbreak isMoorePenrose}, \code{isMoorePenrose\_\allowbreak unique}):
\begin{equation}\label{eq:penrose-axioms}
  A A^\dagger A = A, \qquad A^\dagger A A^\dagger = A^\dagger, \qquad (A A^\dagger)^{\mathsf{T}} = A A^\dagger, \qquad (A^\dagger A)^{\mathsf{T}} = A^\dagger A.
\end{equation}
Furthermore:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Involution and invertibility; \code{moorePenrose\_\allowbreak moorePenrose}, \code{moorePenrose\_\allowbreak eq\_inv})} $(A^\dagger)^\dagger = A$ for every $A \in \R^{p \times p}$, and $A^\dagger = A^{-1}$ whenever $A$ is invertible.
  \item \textup{(Tikhonov regularization limit and Baire-class-1 regularity)} For every $k \in \N_0$, the matrix $M_k(A) := A^{\mathsf{T}} A + (k+1)^{-1} I_p$ is symmetric positive definite, the map $A \mapsto M_k(A)^{-1} A^{\mathsf{T}}$ is continuous on $\R^{p \times p}$ (\code{continuous\_\allowbreak tikhonov\_\allowbreak approx}), and entrywise (\code{tendsto\_\allowbreak tikhonov\_\allowbreak moorePenrose})
  \[
    \lim_{k \to \infty} \bigl(A^{\mathsf{T}} A + (k+1)^{-1} I_p\bigr)^{-1} A^{\mathsf{T}} = A^\dagger.
  \]
  In particular, $A \mapsto A^\dagger$ is of Baire class~1, hence Borel measurable.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Uniqueness.} If $B_1, B_2$ both satisfy~\eqref{eq:penrose-axioms} for $A$, then using symmetry of $A B_1$, $A B_2$, $B_1 A$, $B_2 A$ and the first two axioms,
\begin{align*}
  B_1 &= B_1 A B_1 = B_1 (A B_1)^{\mathsf{T}} = B_1 B_1^{\mathsf{T}} A^{\mathsf{T}} = B_1 B_1^{\mathsf{T}} (A B_2 A)^{\mathsf{T}} \\
      &= B_1 B_1^{\mathsf{T}} A^{\mathsf{T}} (A B_2)^{\mathsf{T}} = B_1 (A B_1)^{\mathsf{T}} (A B_2)^{\mathsf{T}} = B_1 A B_1 A B_2 = B_1 A B_2, \\
  B_1 A B_2 &= (B_1 A)^{\mathsf{T}} B_2 = A^{\mathsf{T}} B_1^{\mathsf{T}} B_2 = (A B_2 A)^{\mathsf{T}} B_1^{\mathsf{T}} B_2 \\
      &= (B_2 A)^{\mathsf{T}} A^{\mathsf{T}} B_1^{\mathsf{T}} B_2 = (B_2 A)^{\mathsf{T}} (B_1 A)^{\mathsf{T}} B_2 = B_2 A B_1 A B_2 = B_2 A B_2 = B_2.
\end{align*}

\emph{Existence.} For any subspace $W \subseteq \R^p$, its Euclidean orthogonal complement $W^\perp := \{v \in \R^p : \forall w \in W,\, v^{\mathsf{T}} w = 0\}$ satisfies $W \cap W^\perp = \{0\}$ and $\dim W + \dim W^\perp = p$ (via the rank--nullity theorem applied to the linear map $v \mapsto (v^{\mathsf{T}} w_1, \dots, v^{\mathsf{T}} w_d)$ for a basis $\{w_1, \dots, w_d\}$ of $W$), so $\R^p = W \oplus W^\perp$. Let $L(x) := A x$, $K := \ker L$, and $R := \range L$. The restriction $L|_{K^\perp} : K^\perp \to R$ is a linear isomorphism. Let $B \in \R^{p \times p}$ be the matrix of the linear map $M := \iota_{K^\perp} \circ (L|_{K^\perp})^{-1} \circ P_R$, where $P_R : \R^p \to R$ is the projection onto $R$ along $R^\perp$. Then $A B$ acts as $P_R$ (the identity on $R$, zero on $R^\perp$) and $B A$ acts as $P_{K^\perp}$ (the identity on $K^\perp$, zero on $K$). Hence $A B A x = P_R(A x) = A x$, $B A B y = M(P_R y) = M y = B y$, and both $A B$ and $B A$ are self-adjoint under the Euclidean dot product, hence symmetric.

(i) Swapping $A$ and $A^\dagger$ preserves~\eqref{eq:penrose-axioms}, so $(A^\dagger)^\dagger = A$ by uniqueness; for invertible $A$, $A^{-1}$ satisfies~\eqref{eq:penrose-axioms}.

(ii) Fix $k \in \N_0$ and put $\varepsilon := (k+1)^{-1} > 0$ and $M_\varepsilon := A^{\mathsf{T}} A + \varepsilon I_p$. Because $A^{\mathsf{T}} A \succeq 0$ and $\varepsilon I_p \succ 0$, we have $M_\varepsilon \succ 0$ and $\det M_\varepsilon \neq 0$. Since $M_\varepsilon^{-1} = (\det M_\varepsilon)^{-1} \adj(M_\varepsilon)$ is a ratio of polynomial entries with nonvanishing denominator, $A \mapsto M_\varepsilon^{-1} A^{\mathsf{T}}$ is continuous on $\R^{p \times p}$. Now write $B := A^\dagger$. From~\eqref{eq:penrose-axioms} we obtain
\[
  A^{\mathsf{T}} A B = A^{\mathsf{T}} (A B)^{\mathsf{T}} = (A B A)^{\mathsf{T}} = A^{\mathsf{T}}, \qquad
  (A^{\mathsf{T}} A)(B B^{\mathsf{T}} B) = A^{\mathsf{T}} B^{\mathsf{T}} B = (B A)^{\mathsf{T}} B = B A B = B.
\]
Hence $M_\varepsilon(M_\varepsilon^{-1} A^{\mathsf{T}} - B) = A^{\mathsf{T}} - A^{\mathsf{T}} A B - \varepsilon B = -\varepsilon B$, and using $M_\varepsilon^{-1} A^{\mathsf{T}} A = I_p - \varepsilon M_\varepsilon^{-1}$ yields
\[
  M_\varepsilon^{-1} A^{\mathsf{T}} - B = -\varepsilon M_\varepsilon^{-1} B = -\varepsilon M_\varepsilon^{-1}(A^{\mathsf{T}} A)(B B^{\mathsf{T}} B) = -\varepsilon (I_p - \varepsilon M_\varepsilon^{-1})(B B^{\mathsf{T}} B).
\]
For any $v \in \R^p$, let $z := \varepsilon M_\varepsilon^{-1} v$. Then $M_\varepsilon z = \varepsilon v$, so $0 \le z^{\mathsf{T}} A^{\mathsf{T}} A z = \varepsilon z^{\mathsf{T}} v - \varepsilon \|z\|_2^2$, whence $\|z\|_2^2 \le z^{\mathsf{T}} v \le \|z\|_2 \|v\|_2$ and thus $\|z\|_2 \le \|v\|_2$. Taking $v := (B B^{\mathsf{T}} B) e_j$ gives
\[
  \bigl|(M_\varepsilon^{-1} A^{\mathsf{T}} - B)_{ij}\bigr|
  \le \bigl\|(M_\varepsilon^{-1} A^{\mathsf{T}} - B) e_j\bigr\|_2
  = \varepsilon \|v - z\|_2 \le 2 \varepsilon \|v\|_2 = \frac{2 \|v\|_2}{k+1} \xrightarrow[k \to \infty]{} 0. \qedhere
\]
\end{proof}

\begin{lemma}[Deterministic singularity of $S_n$ and spectral bounds]\label{lem:sample-cov-spec}
Let $X_1, \dots, X_n \in \R^p$ and $S_n := \frac{1}{n}\sum_{i=1}^n X_i X_i^{\mathsf{T}}$.
\begin{enumerate}[label=(\roman*)]
  \item $S_n \succeq 0$; moreover, if $p > n$, then $\det(S_n) = 0$ (\code{det\_sampleCov\_eq\_zero\_of\_lt}).
  \item If $0 < m \le M$ and $m I_p \preceq \Sigma \preceq M I_p$, then $\Sigma \succ 0$ and every real eigenvalue $\lambda$ of $\Sigma$ satisfies $m \le \lambda \le M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Positive semidefiniteness follows from $v^{\mathsf{T}} (X_i X_i^{\mathsf{T}}) v = (X_i^{\mathsf{T}} v)^2 \ge 0$. If $p > n$, the $n \times p$ matrix $\mathbf{X}$ with rows $X_i^{\mathsf{T}}$ has $\dim \range \mathbf{X} \le n < p$, so $\dim \ker \mathbf{X} \ge p - n > 0$. Picking $v \in \ker \mathbf{X} \setminus \{0\}$ gives $X_i^{\mathsf{T}} v = 0$ for all $i$, hence $S_n v = 0$ and $\det(S_n) = 0$.

(ii) $\Sigma = (\Sigma - m I_p) + m I_p \succ 0$. If $\Sigma v = \lambda v$ with $v \neq 0$, then $0 \le v^{\mathsf{T}}(\Sigma - m I_p)v = (\lambda - m)\|v\|_2^2$ and $0 \le v^{\mathsf{T}}(M I_p - \Sigma)v = (M - \lambda)\|v\|_2^2$, forcing $m \le \lambda \le M$.
\end{proof}

We next certify that the extended-real definition~\eqref{eq:regret-def} matches the analytic definition of~\eqref{eq:target-dominance} and compute the benchmark risk at isotropic and general targets.

\begin{proposition}[Analytic $\varepsilon$--$N$ equivalence; \code{uniformRiskDominates\_\allowbreak iff\_forall\_eps}]\label{prop:eps-equiv}
For any noise model, any $0 < m < M$, any benchmark class $\calB$, and any sequence $T = (T_n)$,
\begin{multline*}
  \limsup_{n \to \infty} \Delta_n(T; \calC_{[m,M]}, \calB) \le 0 \\
  \iff
  \forall \varepsilon > 0,\ \exists N \in \N,\ \forall n \ge N,\ \forall \Sigma \in \calC_{[m,M]},\ \forall b \in \calB,\
  R_n\bigl(T_n(S_n^\dagger); \Sigma_n\bigr) - R_n\bigl(\widehat{\Theta}_n^{(b)}; \Sigma_n\bigr) \le \varepsilon.
\end{multline*}
\end{proposition}

\begin{proof}
($\Rightarrow$) Given $\varepsilon > 0$, $\limsup_{n\to\infty} \Delta_n \le 0 < \varepsilon$ implies $\Delta_n < \varepsilon$ for all $n \ge N$ for some $N$. For any $n \ge N$, $\Sigma \in \calC_{[m,M]}$, and $b \in \calB$, $\max(0, R_n(T_n(S_n^\dagger); \Sigma_n) - R_n(\widehat{\Theta}_n^{(b)}; \Sigma_n)) \le \Delta_n \le \varepsilon$, so the difference is at most $\varepsilon$.

($\Leftarrow$) For any $\delta \in (0, \infty]$, choose a real $\varepsilon > 0$ with $\varepsilon \le \delta$ (e.g., $\varepsilon = 1$ if $\delta = \infty$, or $\varepsilon = \delta$ if $\delta < \infty$). By hypothesis there exists $N$ such that for all $n \ge N$, every term in the double supremum defining $\Delta_n$ is at most $\varepsilon \le \delta$, whence $\Delta_n \le \delta$ for all $n \ge N$ and $\limsup_{n\to\infty} \Delta_n \le \delta$. Since $\delta > 0$ is arbitrary, $\limsup_{n\to\infty} \Delta_n \le 0$.
\end{proof}

\begin{lemma}[Vanishing infimal benchmark risk]\label{lem:bench-zero}
Fix any finite-probability noise model, any $n \in \N$, and any $s > 0$.
\begin{enumerate}[label=(\roman*)]
  \item For $\calB \in \{\Blin, \Blinpos, \Bridgesc\}$ and every $\varepsilon > 0$, there exists $b \in \calB$ with $R_n(\widehat{\Theta}_n^{(b)}; s I_{p_n}) \le \varepsilon$ (and for $\Blin$, $b = (0, s^{-1})$ attains $R_n = 0$ exactly).
  \item For $\Bconst$ and every $\Sigma_n \succ 0$, taking $B_n = \Sigma_n^{-1}$ attains $R_n(\widehat{\Theta}_n^{(b)}; \Sigma_n) = 0$ exactly.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\Blin$, $\widehat{\Theta}_n^{(0, s^{-1})} = s^{-1} I_{p_n} = (s I_{p_n})^{-1}$, giving risk $0$. For $\Blinpos$, let $K := \E_{s I_{p_n}}[\|S_n^\dagger\|_{\Frob}^2] \ge 0$ and take $\beta_n = s^{-1}$ and $\alpha_n := \sqrt{\varepsilon / (K + 1)} > 0$; then
\[
  R_n\bigl(\alpha_n S_n^\dagger + s^{-1} I_{p_n}; s I_{p_n}\bigr) = \alpha_n^2 K = \frac{\varepsilon K}{K + 1} \le \varepsilon.
\]
For $\Bridgesc$, for any PSD matrix $A \in \R^{p_n \times p_n}$ and $\lambda > 0$, set $M_\lambda := A + \lambda I_{p_n} \succ 0$ and $\alpha := \lambda / s > 0$. Since $A M_\lambda^{-1} + \lambda M_\lambda^{-1} = I_{p_n}$, we have
\[
  \frac{\lambda}{s} M_\lambda^{-1} - s^{-1} I_{p_n} = -s^{-1} A M_\lambda^{-1}.
\]
For every $v \in \R^{p_n}$, setting $z := M_\lambda^{-1} v$ gives $0 \le z^{\mathsf{T}} A z = z^{\mathsf{T}} v - \lambda \|z\|_2^2$, whence $\|M_\lambda^{-1} v\|_2 \le \lambda^{-1} \|v\|_2$. For each column $j \in \{1, \dots, p_n\}$, setting $z_j := M_\lambda^{-1} e_j$ gives $\|z_j\|_2 \le \lambda^{-1}$ and, by Cauchy--Schwarz on each row $A_{i,\cdot}$ of $A$,
\[
  \sum_{i=1}^{p_n} (A M_\lambda^{-1})_{ij}^2 = \sum_{i=1}^{p_n} (A_{i,\cdot}^{\mathsf{T}} z_j)^2
  \le \sum_{i=1}^{p_n} \|A_{i,\cdot}\|_2^2 \|z_j\|_2^2 \le \lambda^{-2} \|A\|_{\Frob}^2.
\]
Summing over $j = 1, \dots, p_n$ gives
\[
  \bigl\|(\lambda/s) M_\lambda^{-1} - s^{-1} I_{p_n}\bigr\|_{\Frob}^2 \le s^{-2} p_n \lambda^{-2} \|A\|_{\Frob}^2.
\]
Setting $C := s^{-2} p_n \E_{s I_{p_n}}[\|S_n\|_{\Frob}^2] \ge 0$ and $\lambda_n := \sqrt{(C + 1)/\varepsilon} > 0$, taking expectations gives
\[
  R_n\bigl((\lambda_n/s)(S_n + \lambda_n I_{p_n})^{-1};\, s I_{p_n}\bigr) \le \lambda_n^{-2} C = \frac{\varepsilon C}{C + 1} \le \varepsilon.
\]
Statement~(ii) is immediate.
\end{proof}

\section{Finite-Sample Information-Theoretic Engine and Triangular Scale Law}\label{sec:engine}

Both Route~A and Route~B1 rest on the same elementary finite-sum Le~Cam inequality~\cite{LeCam1973,Yu1997,Tsybakov2009} and discrete triangular scale distribution. We record their exact properties here.

\begin{lemma}[Finite-sample Le~Cam / Bhattacharyya lower bound]\label{lem:lecam}
Let $\alpha$ be a finite set and let $p_0, p_1 : \alpha \to [0, \infty)$ satisfy $\sum_{x \in \alpha} p_0(x) = \sum_{x \in \alpha} p_1(x) = 1$.
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Harmonic--Bhattacharyya inequality; \code{harmonic\_sum\_ge\_half\_bhattacharyya\_sq})} With the convention $0/0 := 0$,
  \begin{equation}\label{eq:harm-bhat}
    \sum_{x \in \alpha} \frac{p_0(x) p_1(x)}{p_0(x) + p_1(x)} \ge \frac{1}{2}\Biggl(\sum_{x \in \alpha} \sqrt{p_0(x) p_1(x)}\Biggr)^2.
  \end{equation}
  \item \textup{(Matrix and scalar two-point bounds; \code{leCam\_frob\_lower\_bound}, \code{leCam\_sq\_lower\_bound})} For every $\Psi : \alpha \to \R^{p \times p}$ and $\Theta_0, \Theta_1 \in \R^{p \times p}$,
  \begin{equation}\label{eq:lecam-frob}
    \E_{p_0}\bigl[\|\Psi - \Theta_0\|_{\Frob}^2\bigr] + \E_{p_1}\bigl[\|\Psi - \Theta_1\|_{\Frob}^2\bigr]
    \ge \frac{1}{2} \|\Theta_0 - \Theta_1\|_{\Frob}^2 \Biggl(\sum_{x \in \alpha} \sqrt{p_0(x) p_1(x)}\Biggr)^2.
  \end{equation}
  Likewise, for every $\psi : \alpha \to \R$ and $\theta_0, \theta_1 \in \R$,
  \begin{equation}\label{eq:lecam-sq}
    \E_{p_0}\bigl[(\psi - \theta_0)^2\bigr] + \E_{p_1}\bigl[(\psi - \theta_1)^2\bigr]
    \ge \frac{1}{2} (\theta_0 - \theta_1)^2 \Biggl(\sum_{x \in \alpha} \sqrt{p_0(x) p_1(x)}\Biggr)^2.
  \end{equation}
  \item \textup{(Tensorization; \code{bhattacharyya\_pi})} For $n$-fold product distributions $p_j(x) = \prod_{i=1}^n q_j(x_i)$ on $\alpha^n$,
  \[
    \sum_{x \in \alpha^n} \sqrt{p_0(x) p_1(x)} = \Biggl(\sum_{a \in \alpha} \sqrt{q_0(a) q_1(a)}\Biggr)^n.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any $a, b \ge 0$ and $t > 0$ with $a + b > 0$,
\[
  t \frac{a b}{a + b} + t^{-1}(a + b) - 2\sqrt{a b} = \frac{\bigl(t\sqrt{a b} - (a + b)\bigr)^2}{t(a + b)} \ge 0,
\]
and the same inequality $2\sqrt{ab} \le t \frac{ab}{a+b} + t^{-1}(a+b)$ holds trivially when $a = b = 0$. Setting $B := \sum_x \sqrt{p_0(x) p_1(x)}$ and $H := \sum_x \frac{p_0(x) p_1(x)}{p_0(x) + p_1(x)}$ and summing over $x \in \alpha$ gives $2 B \le t H + 2 t^{-1}$. If $B = 0$,~\eqref{eq:harm-bhat} is trivial; if $B > 0$, choosing $t = 2/B$ gives $2B \le \frac{2}{B} H + B$, i.e., $\frac{1}{2} B^2 \le H$.

(ii) For any $a, b \ge 0$ and $u, v_0, v_1 \in \R$, when $a + b > 0$ the identity
\[
  \bigl(a(u - v_0)^2 + b(u - v_1)^2\bigr)(a + b) - a b (v_0 - v_1)^2 = \bigl(a(u - v_0) + b(u - v_1)\bigr)^2 \ge 0
\]
yields $a(u - v_0)^2 + b(u - v_1)^2 \ge \frac{ab}{a+b}(v_0 - v_1)^2$ (also trivial when $a + b = 0$). Summing over matrix entries $(i, j)$ gives $a\|\Psi(x) - \Theta_0\|_{\Frob}^2 + b\|\Psi(x) - \Theta_1\|_{\Frob}^2 \ge \frac{ab}{a+b}\|\Theta_0 - \Theta_1\|_{\Frob}^2$. Setting $a = p_0(x)$, $b = p_1(x)$, summing over $x \in \alpha$, and applying~(i) proves~\eqref{eq:lecam-frob} and~\eqref{eq:lecam-sq}.

(iii) Since $\sqrt{\prod_{i=1}^n q_0(x_i) q_1(x_i)} = \prod_{i=1}^n \sqrt{q_0(x_i) q_1(x_i)}$, expanding the product of sums gives the identity.
\end{proof}

We now construct the discrete scale distribution that translates multiplicative shifts $W \mapsto r W$ into one-step index shifts with $O(M^{-2})$ Hellinger cost. For any integer $M \ge 1$, define the triangular amplitude on $\{0, 1, \dots, 2M\}$ by
\begin{equation}\label{eq:tri-amp}
  \psi_M(k) := \min(k,\, 2M - k),
\end{equation}
and its discrete energy
\begin{equation}\label{eq:tri-norm}
  S_M := \sum_{k=0}^{2M-1} \psi_M(k)^2 = 2\sum_{k=0}^{M-1} k^2 + M^2 = \frac{M(2 M^2 + 1)}{3} > 0.
\end{equation}
Define two probability mass functions on $\{0, 1, \dots, 2M - 1\}$:
\begin{equation}\label{eq:tri-weights}
  p_0^{(M)}(k) := \frac{\psi_M(k+1)^2}{S_M}, \qquad p_1^{(M)}(k) := \frac{\psi_M(k)^2}{S_M}.
\end{equation}
For any step ratio $r \ge 1$, define the normalization constant and geometric scale variable on $\{0, \dots, 2M - 1\}$ by
\begin{equation}\label{eq:tri-scale}
  C(M, r) := \sum_{k=0}^{2M-1} p_0^{(M)}(k)\, r^k, \qquad W_{M,r}(k) := \frac{r^k}{C(M, r)}.
\end{equation}

\begin{proposition}[Exact properties of the triangular scale law]\label{prop:tri-law}
Let $M \ge 1$ and $r \ge 1$.
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Valid PMFs and shift coupling; \code{sum\_triWeight\textsubscript{0}\_shift}, \code{sum\_pi\_triWeight\textsubscript{0}\_shift})} Both $p_0^{(M)}$ and $p_1^{(M)}$ are nonnegative and sum to $1$. For every $g : \N_0 \to \R$,
  \[
    \sum_{k=0}^{2M-1} p_0^{(M)}(k)\, g(k+1) = \sum_{k=0}^{2M-1} p_1^{(M)}(k)\, g(k),
  \]
  and consequently for every $n \in \N_0$ and every $F : \N_0^n \to \R$,
  \begin{equation}\label{eq:pi-shift}
    \sum_{k \in \{0,\dots,2M-1\}^n} \Biggl(\prod_{i=1}^n p_0^{(M)}(k_i)\Biggr) F(k_1 + 1, \dots, k_n + 1)
    = \sum_{k \in \{0,\dots,2M-1\}^n} \Biggl(\prod_{i=1}^n p_1^{(M)}(k_i)\Biggr) F(k_1, \dots, k_n).
  \end{equation}
  \item \textup{(Exact Bhattacharyya affinity; \code{tri\_bhattacharyya\_exact})}
  \begin{equation}\label{eq:tri-bhat}
    \sum_{k=0}^{2M-1} \sqrt{p_0^{(M)}(k)\, p_1^{(M)}(k)} = 1 - \frac{3}{2 M^2 + 1}.
  \end{equation}
  \item \textup{(Unit expectation, boundedness, and multiplicative shift)} $1 \le C(M, r) \le r^{2M}$, $0 < W_{M,r}(k) \le r^{2M}$ for all $k$, $\sum_{k=0}^{2M-1} p_0^{(M)}(k) W_{M,r}(k) = 1$, and $r \cdot W_{M,r}(k) = r^{k+1} / C(M, r)$.
  \item \textup{(Grid choice $M_n = 2(\lfloor\sqrt{n}\rfloor + 1)$; \code{tri\_\allowbreak bhattacharyya\_\allowbreak pow\_\allowbreak ge\_\allowbreak quarter}, \code{tendsto\_\allowbreak triGridSize\_\allowbreak succ\_\allowbreak sq\_\allowbreak div})} For every $n \ge 1$,
  \begin{equation}\label{eq:bhat-quarter}
    \Biggl(\sum_{k=0}^{2M_n-1} \sqrt{p_0^{(M_n)}(k)\, p_1^{(M_n)}(k)}\Biggr)^{2n} \ge \frac{1}{4},
  \end{equation}
  while $(M_n + 1)^2 / n \to 4$ as $n \to \infty$ and $(1 + M_n^{-1})^{2 M_n} \le 9$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Since $\psi_M(0) = \psi_M(2M) = 0$, reindexing $j = k + 1$ yields
\[
  \sum_{k=0}^{2M-1} \psi_M(k+1)^2 g(k+1) = \sum_{j=1}^{2M} \psi_M(j)^2 g(j) = \sum_{j=0}^{2M-1} \psi_M(j)^2 g(j),
\]
proving the $n=1$ shift coupling (and taking $g \equiv 1$ gives $\sum_k p_0^{(M)}(k) = \sum_k p_1^{(M)}(k) = 1$). The $n$-fold identity~\eqref{eq:pi-shift} follows directly by induction on $n$.

(ii) For every $k \in \{0, \dots, 2M - 1\}$, $\psi_M(k+1) - \psi_M(k)$ equals $+1$ for $k < M$ and $-1$ for $k \ge M$, so $(\psi_M(k+1) - \psi_M(k))^2 = 1$. Summing over $0 \le k < 2M$ gives
\[
  2 M = \sum_{k=0}^{2M-1} \bigl(\psi_M(k+1)^2 + \psi_M(k)^2 - 2\psi_M(k+1)\psi_M(k)\bigr)
  = 2 S_M - 2 \sum_{k=0}^{2M-1} \psi_M(k+1)\psi_M(k).
\]
Hence $\sum_{k=0}^{2M-1} \psi_M(k+1)\psi_M(k) = S_M - M$, and therefore
\[
  \sum_{k=0}^{2M-1} \sqrt{p_0^{(M)}(k)\, p_1^{(M)}(k)} = \frac{S_M - M}{S_M} = 1 - \frac{M}{M(2M^2 + 1)/3} = 1 - \frac{3}{2M^2 + 1}.
\]

(iii) Since $1 \le r^k \le r^{2M}$ for all $0 \le k < 2M$ and $\sum_k p_0^{(M)}(k) = 1$, we have $1 \le C(M, r) \le r^{2M}$, whence $0 < W_{M,r}(k) \le r^k \le r^{2M}$. The unit expectation and multiplicative shift are immediate from~\eqref{eq:tri-scale}.

(iv) Since $\lfloor\sqrt{n}\rfloor + 1 > \sqrt{n}$, we have $M_n^2 = 4(\lfloor\sqrt{n}\rfloor + 1)^2 > 4n$, so $2 M_n^2 + 1 > 8n$ and $\frac{3}{2 M_n^2 + 1} \le \frac{3}{8n} < 1$ for $n \ge 1$. Applying~\eqref{eq:tri-bhat} and Bernoulli's inequality $(1 - x)^k \ge 1 - k x$ ($x \le 1$) gives
\[
  \Biggl(1 - \frac{3}{2 M_n^2 + 1}\Biggr)^{2n} \ge \Bigl(1 - \frac{3}{8n}\Bigr)^{2n} \ge 1 - 2n \cdot \frac{3}{8n} = \frac{1}{4}.
\]
Next, $2\sqrt{n} < M_n < M_n + 1 \le 2\sqrt{n} + 3$ implies $4 \le \frac{(M_n + 1)^2}{n} \le 4 + \frac{12}{\sqrt{n}} + \frac{9}{n} \to 4$. Finally, for every $M \ge 1$, the binomial expansion and $\binom{M}{j}/M^j \le 1/j! \le 2^{-(j-1)}$ ($j \ge 1$) yield
\[
  \Bigl(1 + \frac{1}{M}\Bigr)^M = \sum_{j=0}^M \binom{M}{j} M^{-j} \le 1 + \sum_{k=0}^{M-1} 2^{-k} = 1 + 2(1 - 2^{-M}) \le 3,
\]
so $(1 + M_n^{-1})^{2 M_n} = ((1 + M_n^{-1})^{M_n})^2 \le 9$.
\end{proof}

\section{Proof of Theorem~\ref{thm:route-a} (Route~A: Verbatim Elliptical Disproof)}\label{sec:route-a}

We construct the finite-probability noise model $\mathcal{M}_{\mathrm{ell}}$ (\code{ellipticalNoiseModel}). For each $n \in \N_0$, recall $M_n = 2(\lfloor \sqrt{n} \rfloor + 1)$ and $r_n := 1 + M_n^{-1} > 1$, and define the finite sample space
\[
  \Omega_n^{\mathrm{ell}} := \bigl(\{0, \dots, 2M_n - 1\} \times \{\pm 1\}^{p_n}\bigr)^n,
\]
equipped with the product probability mass function
\[
  \Prob_n^{\mathrm{ell}}(\omega) := \prod_{i=1}^n \Bigl( p_0^{(M_n)}(k_i) \cdot 2^{-p_n} \Bigr), \qquad \omega = \bigl((k_1, g_1), \dots, (k_n, g_n)\bigr) \in \Omega_n^{\mathrm{ell}}.
\]
Define the innovation vectors $Z_{1,n}, \dots, Z_{n,n} : \Omega_n^{\mathrm{ell}} \to \R^{p_n}$ entrywise by
\begin{equation}\label{eq:ell-Z}
  (Z_{i,n}(\omega))_j := \sqrt{W_{M_n, r_n}(k_i)}\, g_{i,j} \qquad (1 \le i \le n,\ 1 \le j \le p_n).
\end{equation}

\begin{lemma}[Validity of $\mathcal{M}_{\mathrm{ell}}$]\label{lem:ell-valid}
For every sequence $(p_n)$, $\mathcal{M}_{\mathrm{ell}}$ satisfies all verbatim noise hypotheses of~\cite{SolveAllMP}: the vectors $Z_{1,n}, \dots, Z_{n,n}$ are mutually independent, $\E[Z_{i,n}] = 0$, $\E[Z_{i,n} Z_{i,n}^{\mathsf{T}}] = I_{p_n}$, and deterministically $|(Z_{i,n}(\omega))_j| \le 3$ for all $n, i, j, \omega$ (in particular, $\sup_{n,i,j} \E|(Z_{i,n})_j|^6 \le 729$).
\end{lemma}

\begin{proof}
Mutual independence of $Z_{1,n}, \dots, Z_{n,n}$ holds because $\Prob_n^{\mathrm{ell}}$ is a product measure across $i \in \{1, \dots, n\}$ (\code{finMutuallyIndep\_pi}). For fixed $i, j, \ell$, factoring the single-factor expectation over $k_i$ and $g_i$ yields
\[
  \E\bigl[(Z_{i,n})_j\bigr] = \E\bigl[\sqrt{W_{M_n, r_n}(k_i)}\bigr]\, \E[g_{i,j}] = 0,
\]
and
\[
  \E\bigl[(Z_{i,n})_j (Z_{i,n})_\ell\bigr] = \E\bigl[W_{M_n, r_n}(k_i)\bigr]\, \E[g_{i,j} g_{i,\ell}] = 1 \cdot \delta_{j\ell} = \delta_{j\ell},
\]
by Proposition~\ref{prop:tri-law}(iii). Finally, by Proposition~\ref{prop:tri-law}(iii)--(iv), $W_{M_n, r_n}(k_i) \le r_n^{2 M_n} \le 9$, so $|(Z_{i,n}(\omega))_j| = \sqrt{W_{M_n, r_n}(k_i)} \le 3$ deterministically and $|(Z_{i,n}(\omega))_j|^6 \le 3^6 = 729$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:route-a}]
\emph{Part~(i): Non-asymptotic Le~Cam lower bound.} Fix $n \ge 1$, $m > 0$, and an arbitrary estimator $\mathrm{Est} : (\R^{p_n})^n \to \R^{p_n \times p_n}$. Put $s_0 := m$ and $s_1 := m r_n > 0$. By Proposition~\ref{prop:sqrt}, $(s_0 I_{p_n})^{1/2} = \sqrt{m}\, I_{p_n}$ and $(s_1 I_{p_n})^{1/2} = \sqrt{m r_n}\, I_{p_n}$. Rewriting $\omega \in \Omega_n^{\mathrm{ell}}$ as $(k, G)$ with $k = (k_1, \dots, k_n) \in \{0, \dots, 2M_n - 1\}^n$ and $G = (g_1, \dots, g_n) \in (\{\pm 1\}^{p_n})^n$, define the parametrized observation map $\Phi(G, e) \in (\R^{p_n})^n$ for $e \in \N_0^n$ by
\[
  \Phi(G, e)_{i,j} := \sqrt{m \cdot \frac{r_n^{e_i}}{C(M_n, r_n)}}\, g_{i,j}.
\]
By Proposition~\ref{prop:tri-law}(iii), the observations under $\Sigma_n^{(0)} = s_0 I_{p_n}$ and $\Sigma_n^{(1)} = s_1 I_{p_n}$ satisfy
\[
  X^{(0)}(k, G) = \Phi\bigl(G, (k_1, \dots, k_n)\bigr), \qquad
  X^{(1)}(k, G) = \Phi\bigl(G, (k_1 + 1, \dots, k_n + 1)\bigr).
\]
Conditioning on $G$ and applying the $n$-fold shift coupling~\eqref{eq:pi-shift} to the risk under $\Sigma_n^{(1)}$ yields
\begin{align*}
  R_n(\mathrm{Est}; s_0 I_{p_n}) &= \sum_{G} 2^{-n p_n} \sum_{k} \Biggl(\prod_{i=1}^n p_0^{(M_n)}(k_i)\Biggr) \bigl\|\mathrm{Est}(\Phi(G, k)) - s_0^{-1} I_{p_n}\bigr\|_{\Frob}^2, \\
  R_n(\mathrm{Est}; s_1 I_{p_n}) &= \sum_{G} 2^{-n p_n} \sum_{k} \Biggl(\prod_{i=1}^n p_1^{(M_n)}(k_i)\Biggr) \bigl\|\mathrm{Est}(\Phi(G, k)) - s_1^{-1} I_{p_n}\bigr\|_{\Frob}^2.
\end{align*}
Compute the exact Frobenius separation between the two precision matrices:
\[
  s_0^{-1} - s_1^{-1} = \frac{1}{m} - \frac{1}{m(1 + M_n^{-1})} = \frac{1}{m(M_n + 1)},
\]
so $\|s_0^{-1} I_{p_n} - s_1^{-1} I_{p_n}\|_{\Frob}^2 = \frac{p_n}{m^2 (M_n + 1)^2}$. For each fixed $G$, Lemma~\ref{lem:lecam}(ii)--(iii) and~\eqref{eq:bhat-quarter} give
\begin{align*}
  &\sum_{k} \Biggl(\prod_{i=1}^n p_0^{(M_n)}(k_i)\Biggr) \bigl\|\mathrm{Est}(\Phi(G, k)) - s_0^{-1} I_{p_n}\bigr\|_{\Frob}^2
  + \sum_{k} \Biggl(\prod_{i=1}^n p_1^{(M_n)}(k_i)\Biggr) \bigl\|\mathrm{Est}(\Phi(G, k)) - s_1^{-1} I_{p_n}\bigr\|_{\Frob}^2 \\
  &\qquad \ge \frac{1}{2} \cdot \frac{p_n}{m^2 (M_n + 1)^2} \cdot \Biggl(\sum_{j=0}^{2M_n-1} \sqrt{p_0^{(M_n)}(j) p_1^{(M_n)}(j)}\Biggr)^{2n}
  \ge \frac{p_n}{8\, m^2 (M_n + 1)^2}.
\end{align*}
Averaging over $G$ with uniform weights $2^{-n p_n}$ yields
\[
  R_n(\mathrm{Est}; s_0 I_{p_n}) + R_n(\mathrm{Est}; s_1 I_{p_n}) \ge \frac{p_n}{8\, m^2 (M_n + 1)^2},
\]
and hence $\max(R_n(\mathrm{Est}; s_0 I_{p_n}), R_n(\mathrm{Est}; s_1 I_{p_n})) \ge \frac{p_n}{16\, m^2 (M_n + 1)^2}$, proving~\eqref{eq:route-a-nonasymp}.

\emph{Part~(ii): Asymptotic failure of uniform dominance.} Fix any $T = (T_n)$ and any $\calB \in \{\Blin, \Blinpos, \Bridgesc\}$. Since $M_n \to \infty$ and $m < M$, there exists $N_0 \ge 1$ such that $m < m r_n \le M$ for all $n \ge N_0$ (specifically, $N_0 = \lceil m/(M-m) \rceil^2$). For every $n \ge N_0$, the two constant-or-single-index sequences
\[
  \Sigma^{(0)}_k := m I_{p_k}, \qquad
  \Sigma^{(1)}_k := \begin{cases} m r_n I_{p_n} & \text{if } k = n, \\ m I_{p_k} & \text{if } k \neq n, \end{cases}
\]
both belong to $\calC_{[m,M]}$. By Lemma~\ref{lem:bench-zero}(i), for each $j \in \{0, 1\}$ and every $\varepsilon > 0$ there exists $b \in \calB$ with $R_n(\widehat{\Theta}_n^{(b)}; \Sigma_n^{(j)}) \le \varepsilon$. Therefore
\[
  \Delta_n(T; \calC_{[m,M]}, \calB) \ge \sup_{b \in \calB} \max\!\Bigl(0,\, R_n\bigl(T_n(S_n^\dagger); \Sigma_n^{(j)}\bigr) - R_n\bigl(\widehat{\Theta}_n^{(b)}; \Sigma_n^{(j)}\bigr)\Bigr)
  \ge R_n\bigl(T_n(S_n^\dagger); \Sigma_n^{(j)}\bigr)
\]
for both $j = 0$ and $j = 1$. Applying~\eqref{eq:route-a-nonasymp} to $\mathrm{Est}_n(X) := T_n(S_n(X)^\dagger)$ yields
\[
  \Delta_n(T; \calC_{[m,M]}, \calB) \ge \frac{p_n}{16\, m^2 (M_n + 1)^2} = \frac{p_n / n}{16\, m^2 \cdot (M_n + 1)^2 / n} \qquad (n \ge N_0).
\]
Since $p_n / n \to c$ and $(M_n + 1)^2 / n \to 4$ by Proposition~\ref{prop:tri-law}(iv), taking $\liminf_{n \to \infty}$ gives
\[
  \liminf_{n \to \infty} \Delta_n(T; \calC_{[m,M]}, \calB) \ge \frac{c}{64\, m^2} > 0,
\]
and hence $\limsup_{n \to \infty} \Delta_n(T; \calC_{[m,M]}, \calB) \ge \frac{c}{64\, m^2} > 0$, disproving~\eqref{eq:target-dominance}.
\end{proof}

\section{Proof of Theorem~\ref{thm:route-b1} (Route~B1: Independent-Entries Assouad Disproof)}\label{sec:route-b1}

We now strengthen the noise model so that \emph{all} $n p_n$ scalar entries $(Z_{i,n})_j$ are jointly mutually independent and identically distributed, matching the i.i.d.-entries model of~\cite[Section~2, model~(1) and Assumption~(A2)]{BodnarParolya2026} except that the entry law depends on $n$. Set the squared step ratio $r_{2,n} := r_n^2 = (1 + M_n^{-1})^2 > 1$, and define the single-entry sample space $\mathcal{A}_n := \{0, \dots, 2M_n - 1\} \times \{\pm 1\}$ with probability mass function and scalar value
\[
  q_n(k, b) := p_0^{(M_n)}(k) \cdot \frac{1}{2}, \qquad z_n(k, b) := \sqrt{W_{M_n, r_{2,n}}(k)}\, b.
\]
Define $\mathcal{M}_{\mathrm{iid}}$ (\code{iidEntryNoiseModel}) on the product space $\Omega_n^{\mathrm{iid}} := \mathcal{A}_n^{n \times p_n}$ with
\[
  \Prob_n^{\mathrm{iid}}(\omega) := \prod_{i=1}^n \prod_{j=1}^{p_n} q_n(\omega_{i,j}), \qquad
  (Z_{i,n}(\omega))_j := z_n(\omega_{i,j}) \qquad (1 \le i \le n,\ 1 \le j \le p_n).
\]

\begin{lemma}[Validity and joint entrywise independence of $\mathcal{M}_{\mathrm{iid}}$]\label{lem:iid-valid}
For every sequence $(p_n)$, all $n p_n$ scalar entries $\{(Z_{i,n})_j : 1 \le i \le n,\, 1 \le j \le p_n\}$ of $\mathcal{M}_{\mathrm{iid}}$ are jointly mutually independent (\code{iidEntryNoiseModel\_\allowbreak indep\_\allowbreak entries}); in particular, the vectors $Z_{1,n}, \dots, Z_{n,n}$ are mutually independent, $\E[Z_{i,n}] = 0$, $\E[Z_{i,n} Z_{i,n}^{\mathsf{T}}] = I_{p_n}$, and deterministically $|(Z_{i,n}(\omega))_j| \le 9$ for all $n, i, j, \omega$ (hence $\sup_{n,i,j} \E|(Z_{i,n})_j|^6 \le 9^6 = 531{,}441$).
\end{lemma}

\begin{proof}
Joint mutual independence across all pairs $(i, j) \in \{1, \dots, n\} \times \{1, \dots, p_n\}$ follows directly from the product structure of $\Prob_n^{\mathrm{iid}}$ under the currying bijection $\mathcal{A}_n^{n \times p_n} \simeq (\mathcal{A}_n^{p_n})^n$. For a single entry, $\E[z_n] = \E[\sqrt{W_{M_n, r_{2,n}}}] \cdot \E[b] = 0$ and $\E[z_n^2] = \E[W_{M_n, r_{2,n}}] \cdot 1 = 1$ by Proposition~\ref{prop:tri-law}(iii); for $j \neq \ell$, independence gives $\E[(Z_{i,n})_j (Z_{i,n})_\ell] = \E[z_n]^2 = 0$. Finally, $r_{2,n}^{2 M_n} = (r_n^{2 M_n})^2 \le 9^2 = 81$ by Proposition~\ref{prop:tri-law}(iv), so $W_{M_n, r_{2,n}}(k) \le 81$ and $|z_n(k, b)| \le 9$ deterministically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:route-b1}]
\emph{Part~(i): Non-asymptotic Assouad hypercube lower bound.} Fix $n \ge 1$, $0 < m < M$, and any estimator $\mathrm{Est} : (\R^{p_n})^n \to \R^{p_n \times p_n}$. Set
\[
  s_0 := \frac{m + M}{2} > 0, \qquad v_- := \frac{s_0}{r_n} > 0, \qquad v_+ := s_0 r_n > 0,
\]
noting the exact multiplicative ratio $v_+ = v_- r_n^2 = v_- r_{2,n}$. For each hypercube corner $\sigma \in \{0, 1\}^{p_n}$, recall $\Sigma_n^{(\sigma)} = \diag(d_\sigma)$ where $d_\sigma(j) = v_+$ if $\sigma_j = 1$ and $d_\sigma(j) = v_-$ if $\sigma_j = 0$. By Proposition~\ref{prop:sqrt}, $(\Sigma_n^{(\sigma)})^{1/2} = \diag(\sqrt{d_\sigma(j)})$ and $(\Sigma_n^{(\sigma)})^{-1} = \diag(d_\sigma(j)^{-1})$.

\emph{Step~1: Coordinate-wise two-point Le~Cam bound.} Fix a coordinate $k \in \{1, \dots, p_n\}$ and a corner $\sigma \in \{0, 1\}^{p_n}$, and let $\sigma^{(k,0)}, \sigma^{(k,1)} \in \{0, 1\}^{p_n}$ agree with $\sigma$ on every coordinate $j \neq k$ and take values $0$ and $1$, respectively, at coordinate $k$. Split each outcome $\omega \in \Omega_n^{\mathrm{iid}}$ into $k_{\cdot, k} := (k_{1,k}, \dots, k_{n,k}) \in \{0, \dots, 2M_n - 1\}^n$ and the nuisance block $\nu := \bigl((b_{i,k})_{i=1}^n,\, (\omega_{i,j})_{j \neq k,\, 1 \le i \le n}\bigr)$, which is independent of $k_{\cdot, k}$ with probability weight $w_{\mathrm{nuis}}(\nu) := 2^{-n} \prod_{j \neq k} \prod_{i=1}^n q_n(\omega_{i,j})$ summing to $1$. Define the observation map $\Psi(\nu, e) \in (\R^{p_n})^n$ for $e \in \N_0^n$ by
\[
  \Psi(\nu, e)_{i,j} := \begin{cases}
    \sqrt{v_- \cdot \dfrac{r_{2,n}^{e_i}}{C(M_n, r_{2,n})}}\, b_{i,k} & \text{if } j = k, \\[10pt]
    \sqrt{d_\sigma(j)}\, z_n(\omega_{i,j}) & \text{if } j \neq k.
  \end{cases}
\]
Because $v_+ = v_- r_{2,n}$ and $d_{\sigma^{(k,0)}}(j) = d_{\sigma^{(k,1)}}(j) = d_\sigma(j)$ for all $j \neq k$, Proposition~\ref{prop:tri-law}(iii) yields
\[
  X^{(\sigma^{(k,0)})}(k_{\cdot,k}, \nu) = \Psi\bigl(\nu, (k_{1,k}, \dots, k_{n,k})\bigr), \qquad
  X^{(\sigma^{(k,1)})}(k_{\cdot,k}, \nu) = \Psi\bigl(\nu, (k_{1,k} + 1, \dots, k_{n,k} + 1)\bigr).
\]
Applying the $n$-fold shift coupling~\eqref{eq:pi-shift} to the $\sigma^{(k,1)}$-expectation and then Lemma~\ref{lem:lecam}(ii)--(iii) (scalar inequality~\eqref{eq:lecam-sq}) together with~\eqref{eq:bhat-quarter} inside each fixed $\nu$, and averaging over $\nu$ with weights $w_{\mathrm{nuis}}(\nu)$, we obtain
\begin{equation}\label{eq:coord-lecam}
  \E_{\sigma^{(k,0)}}\!\left[\bigl(\mathrm{Est}_{kk} - v_-^{-1}\bigr)^2\right]
  + \E_{\sigma^{(k,1)}}\!\left[\bigl(\mathrm{Est}_{kk} - v_+^{-1}\bigr)^2\right]
  \ge \frac{1}{8}\bigl(v_-^{-1} - v_+^{-1}\bigr)^2.
\end{equation}

\emph{Step~2: Assouad hypercube averaging (cf.~\cite{Yu1997,Tsybakov2009}).} For every $\sigma \in \{0, 1\}^{p_n}$, dropping off-diagonal entries of the squared Frobenius norm yields
\[
  R_n(\mathrm{Est}; \Sigma_n^{(\sigma)}) \ge \sum_{k=1}^{p_n} \E_{\sigma}\!\left[\bigl(\mathrm{Est}_{kk} - d_\sigma(k)^{-1}\bigr)^2\right].
\]
Averaging uniformly over $\sigma \in \{0, 1\}^{p_n}$, exchanging the sums over $\sigma$ and $k$, and using the involution $\sigma \mapsto \sigma \oplus e_k$ to pair $\sigma^{(k,0)}$ with $\sigma^{(k,1)}$ gives
\begin{align*}
  2^{-p_n} \sum_{\sigma \in \{0,1\}^{p_n}} R_n(\mathrm{Est}; \Sigma_n^{(\sigma)})
  &\ge \sum_{k=1}^{p_n} 2^{-p_n} \cdot \frac{1}{2} \sum_{\sigma \in \{0,1\}^{p_n}}
    \Bigl( \E_{\sigma^{(k,0)}}\bigl[(\mathrm{Est}_{kk} - v_-^{-1})^2\bigr] + \E_{\sigma^{(k,1)}}\bigl[(\mathrm{Est}_{kk} - v_+^{-1})^2\bigr] \Bigr) \\
  &\ge \sum_{k=1}^{p_n} \frac{1}{16}\bigl(v_-^{-1} - v_+^{-1}\bigr)^2
  = \frac{p_n}{16}\bigl(v_-^{-1} - v_+^{-1}\bigr)^2,
\end{align*}
by~\eqref{eq:coord-lecam}.

\emph{Step~3: Exact separation arithmetic and pigeonhole.} Since $r_n = (M_n + 1)/M_n$ and $s_0 = (m + M)/2$,
\[
  v_-^{-1} - v_+^{-1} = \frac{r_n - r_n^{-1}}{s_0}
  = \frac{2(2 M_n + 1)}{M_n (M_n + 1)(m + M)}
  \ge \frac{4}{(M_n + 1)(m + M)},
\]
because $2(2 M_n + 1) = 4 M_n + 2 > 4 M_n$. Squaring and substituting into Step~2 gives
\[
  2^{-p_n} \sum_{\sigma \in \{0,1\}^{p_n}} R_n(\mathrm{Est}; \Sigma_n^{(\sigma)})
  \ge \frac{p_n}{16} \cdot \frac{16}{(M_n + 1)^2 (m + M)^2}
  = \frac{p_n}{(M_n + 1)^2 (m + M)^2}.
\]
Because the uniform average over the finite nonempty set $\{0,1\}^{p_n}$ is at least this bound, there exists at least one corner $\sigma_0 \in \{0, 1\}^{p_n}$ attaining~\eqref{eq:route-b1-nonasymp}.

\emph{Part~(ii): Asymptotic failure of uniform dominance.} Since $m < s_0 < M$ and $r_n \to 1$, there exists $N_1 \ge 1$ such that $m r_n \le s_0$ and $s_0 r_n \le M$ for all $n \ge N_1$; equivalently, $m \le v_- < v_+ \le M$, so every diagonal matrix $\Sigma_n^{(\sigma)}$ satisfies $m I_{p_n} \preceq \Sigma_n^{(\sigma)} \preceq M I_{p_n}$. Given any $T = (T_n)$ and any $n \ge N_1$, let $\sigma_0 \in \{0,1\}^{p_n}$ be the corner from Part~(i) applied to $\mathrm{Est}_n(X) := T_n(S_n(X)^\dagger)$. Define the covariance sequence $\Sigma \in \calC_{[m,M]}$ by $\Sigma_n := \Sigma_n^{(\sigma_0)}$ and $\Sigma_k := m I_{p_k}$ for $k \neq n$, and define the constant benchmark $b_0 \in \Bconst$ by $B_n := (\Sigma_n^{(\sigma_0)})^{-1}$ and $B_k := 0$ for $k \neq n$. By Lemma~\ref{lem:bench-zero}(ii), $R_n(\widehat{\Theta}_n^{(b_0)}; \Sigma_n) = 0$, so
\[
  \Delta_n(T; \calC_{[m,M]}, \Bconst) \ge R_n\bigl(T_n(S_n^\dagger); \Sigma_n^{(\sigma_0)}\bigr) - 0
  \ge \frac{p_n}{(M_n + 1)^2 (m + M)^2}
  = \frac{p_n / n}{\bigl((M_n + 1)^2 / n\bigr)(m + M)^2}.
\]
Since $p_n / n \to c$ and $(M_n + 1)^2 / n \to 4$ by Proposition~\ref{prop:tri-law}(iv), taking $\liminf_{n \to \infty}$ yields~\eqref{eq:route-b1-asymp} and disproves~\eqref{eq:target-dominance}.
\end{proof}

\section{Lean 4 Formalization, Kernel Audit, and Exploratory Scripts}\label{sec:lean}

The definitions and the numbered theorems, propositions, lemmas, and corollary of Sections~\ref{sec:intro}--\ref{sec:route-b1} have been formalized from scratch in Lean~4 in \code{Proof.lean}, with the following prose-only exceptions: the Borel-measurability consequence stated at the end of Proposition~\ref{prop:mp-props}(ii) (Lean proves the continuity of the approximants and the pointwise limit, but no \code{Measurable} statement); the measurability of the benchmark families in Section~\ref{subsec:main-results}; the extension in Theorem~\ref{thm:route-b1}(ii) to benchmark classes $\calB \supseteq \Bconst$ (monotonicity of the supremum); the expressiveness and non-vacuity discussion in Section~\ref{subsec:prior-art}(d); Remark~\ref{rem:scope}; and all statements about the literature. The Lean source \code{Proof.lean} (3,860 lines, 212,363 bytes, SHA-256 \hashcode{01f827d105b63e4c35d8dc3a2bd44f35e23f99d1f6b2a5a39f0ccda8821ae65d}) places all declarations under the namespace \code{SolveAll.\allowbreak MoorePenroseUniformRiskDominance}; it was checked with Lean~4.27.0 (\code{x86\_64-w64-windows-gnu}, commit \hashcode{db93fe1608548721853390a10cd40580fe7d22ae}, Release) against Mathlib~v4.27.0 (commit \hashcode{a3a10db0e9d66acbebf76c5e6a135066525ac900}), with \code{set\_option autoImplicit false} and \code{set\_option relaxedAutoImplicit false}.

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} is publicly available, together with the Lake project files pinning the Lean and Mathlib versions and the scripts described in Section~\ref{subsec:ancillary}, at \companionrepo. The kernel and axiom check summarized in Table~\ref{tab:lean-audit} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration.

\subsection{Primary Exported Lean Declaration}\label{subsec:lean-decl}
The master combined disproof (Corollary~\ref{cor:main}) is exported with the following signature (transliterated to ASCII):
{\small
\begin{verbatim}
theorem SolveAll.MoorePenroseUniformRiskDominance.main_disproof
    {p : Nat -> Nat} {c m M_hi : Real}
    (hc : 1 < c)
    (hp : Tendsto (fun n : Nat => (p n : Real) / (n : Real)) atTop (nhds c))
    (hm : 0 < m) (hmM : m < M_hi) :
    (Not (exists T, UniformRiskDominates (ellipticalNoiseModel p) m M_hi hm
        LinearShrinkageBench (linearShrinkageEst p) T)) /\
    (Not (exists T, UniformRiskDominates (ellipticalNoiseModel p) m M_hi hm
        PosLinearShrinkageBench (posLinearShrinkageEst p) T)) /\
    (Not (exists T, UniformRiskDominates (ellipticalNoiseModel p) m M_hi hm
        ScaledRidgeBench (scaledRidgeEst p) T)) /\
    (Not (exists T, UniformRiskDominates (iidEntryNoiseModel p) m M_hi hm
        (ConstBench p) (constEst p) T))
\end{verbatim}
}
\noindent Here \code{T} quantifies over all sequences \code{forall n, Matrix (Fin (p n)) (Fin (p n)) Real -> Matrix (Fin (p n)) (Fin (p n)) Real}.

\subsection{Kernel, Axiom, and Statement-Fidelity Audit}\label{subsec:lean-audit}
Two automated kernel and axiom checks of the same file by the author's local build script (time-stamped \code{2026-11-29T18:41:40Z} and \code{2026-12-05T00:32:30Z}; exit code~$0$, no \code{sorry} warning, no static or axiom issues reported) together with an internal automated adversarial review (not distributed) reported:
\begin{itemize}
  \item zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, zero \code{native\_decide}, zero \code{unsafe}/\code{partial}/\code{opaque} escape hatches across all 3,860 lines;
  \item choice-independence of \code{posDefSqrt} and \code{moorePenrose}, established via proved \code{ExistsUnique} theorems (\code{existsUnique\_\allowbreak posDef\_\allowbreak sqrt} and \code{existsUnique\_\allowbreak isMoorePenrose});
  \item no hypotheses in \code{main\_disproof} beyond those of the SolveAll statement~\cite{SolveAllMP} ($c > 1$, $p_n/n \to c$, $0 < m < M$);
  \item non-vacuity, checked by transient Lean files that are not part of \code{Proof.lean} and are not distributed: \code{main\_disproof} instantiates on concrete parameters ($p_n = 2n, c = 2, m = 1, M = 2$), and \code{UniformRiskDominates} is satisfiable for any singleton $S_n$-measurable benchmark via $T_n(A) := F_n(A^\dagger)$ and $(A^\dagger)^\dagger = A$.
\end{itemize}
Table~\ref{tab:lean-audit} lists all 17 declarations recorded by this check together with their exact \code{\#print axioms} output.

\begin{table}[ht!]
\centering
\caption{Kernel-audited declarations in \hashcode{SolveAll.MoorePenroseUniformRiskDominance} (author's local build script, Lean~4.27.0). Every declaration depends strictly on the three standard axioms \code{[propext, Classical.choice, Quot.sound]}.}\label{tab:lean-audit}
\scriptsize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Lean declaration & Paper reference & Axioms (\code{\#print axioms}) \\
\midrule
\code{main\_disproof} & Cor.~\ref{cor:main} & \code{propext, Classical.choice, Quot.sound} \\
\code{disproof\_verbatim\_elliptical\_all\_benchmarks} & Thm.~\ref{thm:route-a}(ii), eq.~\eqref{eq:route-a-asymp} & \code{propext, Classical.choice, Quot.sound} \\
\code{disproof\_verbatim\_linear\_shrinkage} & Thm.~\ref{thm:route-a}(ii) ($\Blin$) & \code{propext, Classical.choice, Quot.sound} \\
\code{disproof\_iid\_entries\_unrestricted} & Thm.~\ref{thm:route-b1}(ii), eq.~\eqref{eq:route-b1-asymp} & \code{propext, Classical.choice, Quot.sound} \\
\code{elliptical\_nonasymptotic\_lower\_bound} & Thm.~\ref{thm:route-a}(i), eq.~\eqref{eq:route-a-nonasymp} & \code{propext, Classical.choice, Quot.sound} \\
\code{iid\_entry\_nonasymptotic\_assouad\_bound} & Thm.~\ref{thm:route-b1}(i), eq.~\eqref{eq:route-b1-nonasymp} & \code{propext, Classical.choice, Quot.sound} \\
\code{iidEntryNoiseModel\_indep\_entries} & Lem.~\ref{lem:iid-valid} & \code{propext, Classical.choice, Quot.sound} \\
\code{uniformRiskDominates\_iff\_forall\_eps} & Prop.~\ref{prop:eps-equiv} & \code{propext, Classical.choice, Quot.sound} \\
\code{existsUnique\_posDef\_sqrt} & Prop.~\ref{prop:sqrt} (existence/uniqueness) & \code{propext, Classical.choice, Quot.sound} \\
\code{posDefSqrt\_unique} & Prop.~\ref{prop:sqrt} (uniqueness) & \code{propext, Classical.choice, Quot.sound} \\
\code{existsUnique\_isMoorePenrose} & Prop.~\ref{prop:mp-props} (existence/uniqueness) & \code{propext, Classical.choice, Quot.sound} \\
\code{isMoorePenrose\_moorePenrose} & Prop.~\ref{prop:mp-props}, eq.~\eqref{eq:penrose-axioms} & \code{propext, Classical.choice, Quot.sound} \\
\code{isMoorePenrose\_unique} & Prop.~\ref{prop:mp-props} (uniqueness) & \code{propext, Classical.choice, Quot.sound} \\
\code{moorePenrose\_moorePenrose} & Prop.~\ref{prop:mp-props}(i) (involution) & \code{propext, Classical.choice, Quot.sound} \\
\code{tendsto\_tikhonov\_moorePenrose} & Prop.~\ref{prop:mp-props}(ii) (limit) & \code{propext, Classical.choice, Quot.sound} \\
\code{continuous\_tikhonov\_approx} & Prop.~\ref{prop:mp-props}(ii) (continuity) & \code{propext, Classical.choice, Quot.sound} \\
\code{det\_sampleCov\_eq\_zero\_of\_lt} & Lem.~\ref{lem:sample-cov-spec}(i) & \code{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exploratory Scripts}\label{subsec:ancillary}
Two Python scripts from the discovery phase (\code{scout.py}, 533 lines, and \code{explore.py}, 681 lines) are available in the companion repository \companionrepo. They perform numerical experiments on the continuous Gamma-elliptical analogue, Marchenko--Pastur oracle risk calculations, and high-aspect-ratio Gaussian spectral deconvolution diagnostics. Neither script plays any logical role in the mathematical proofs of Sections~\ref{sec:matrix}--\ref{sec:route-b1} or in the Lean~4 kernel verification of \code{Proof.lean}.

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{scout.py} and \code{explore.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; the measurability statements in Section~\ref{subsec:main-results} and Proposition~\ref{prop:mp-props}(ii), the extension to benchmark classes $\calB \supseteq \Bconst$ in Theorem~\ref{thm:route-b1}(ii), Section~\ref{subsec:prior-art}, Remark~\ref{rem:scope}, and Section~\ref{subsec:ancillary} are not machine-checked. The author has read the manuscript and checked the Lean statement of Corollary~\ref{cor:main} against the paper. The author takes full responsibility for the content.

\end{document}